\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.13in,textheight=8.98in,centering,headheight=14pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xcolor,fancyhdr}
\ifdefined\XeTeXversion
  \usepackage{fontspec}
  \IfFontExistsTF{Helvetica}{\setsansfont{Helvetica}}{}
  \IfFontExistsTF{Charter}{\setmainfont{Charter}}{}
\fi
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{27,60,91}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prescribed Torsion in Intrinsic Fitting Strata of Colored Divisor Addition},
pdfauthor={Chunqing Liu and Chuyu Liu}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\OO}{\mathcal O}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Fitt}{\operatorname{Fitt}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Tors}{\operatorname{tors}_{\Z}}
\newcommand{\roof}{\operatorname{roof}}

\newcommand{\red}{\mathrm{red}}
\newcommand{\amb}{\mathrm{amb}}

\newcommand{\bW}{\overline w}
\newcommand{\ind}{\mathbf 1}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Prescribed Torsion in Intrinsic Fitting Strata\\[4pt]
of Colored Divisor Addition\par}
\vspace{11pt}
{\large Chunqing Liu \qquad Chuyu Liu\par}
\end{center}
\begin{abstract}
We study the finite map which records the divisors \(P_i+Q_i\) and
\(\sum_iP_i\) on a smooth curve. Its source normalizes its reduced image.
For every integer \(q\ge3\) we give profiles with just two consecutive
row lengths for which the total-collision fiber over the integers is free
and a long initial segment of the ambient Fitting strata consists of flat
power neighborhoods of the collision line. On the image the first
\(q\) neighborhoods are unchanged, but the next has torsion of exact
exponent \(q\). We determine every cyclic summand and the jump in each
residue characteristic. For arbitrary profiles we compute the order of
the first image equation. The proof combines integral bases in a finite
exterior power, minors of graded relations, and interpolation at a
configuration with many normalization branches. We also compute two
successive strata of lengths \(149\) and \(148\), and show why their
product formula fails for other profiles.
\end{abstract}
\begingroup\footnotesize
\par
\endgroup

\section{Introduction}\label{sec:intro}
One can measure the size of a normalization fiber by counting its
branches or by taking the length of its coordinate algebra. There is a further
distinction even if we use length throughout. A Fitting stratum of the
normalization can be formed in a smooth ambient space or in the image
itself. The two strata have the same geometric points. Their integral
structures can differ substantially.

Let \(C\) be a smooth geometrically integral quasi-projective curve over
a field. A \emph{profile} consists of a nonempty finite set of labelled
rows and positive integers \(a_i,b_i\). Put
\[
 \ell_i=a_i+b_i,\qquad m=\sum_i a_i,\qquad n=\sum_i b_i,\qquad D=m+n .
\]
Write \(C^{(r)}\) for the symmetric power of degree \(r\). Our map is
\begin{equation}\label{eq:map}
 \begin{aligned}
 \pi:\X=\prod_i(C^{(a_i)}\times C^{(b_i)})&
     \longrightarrow\Y=\prod_i C^{(\ell_i)}\times C^{(m)},\\
 ((P_i,Q_i))_i&\longmapsto ((P_i+Q_i)_i,\textstyle\sum_iP_i).
 \end{aligned}
\end{equation}
Even rows with identical data retain their labels. The last factor is
called the total column. Write \(Z\) for the reduced image, \(\nu:\X\to Z\)
for the induced map and \(M=\nu_*\OO_{\X}\). We shall see that \(\nu\)
is the normalization. Write \(\Delta\) for the reduced image of
\(z\mapsto((\ell_i z)_i,mz)\), and put
\[
 K=I_{Z/\Y},\qquad I=I_{\Delta/\Y},\qquad J=I_{\Delta/Z}=I/K.
\]
We use the same notation for the affine line over \(\Z\), with
scheme-theoretic images. All powers in this paper are ordinary powers.

The strata of length at least \(l\) are
\[
 N_l^{\amb}=V_\Y(\Fitt_{l-1}(\pi_*\OO_{\X})),\qquad
 N_l=V_Z(\Fitt_{l-1}(M)).
\]
In particular \(N_l=Z\times_\Y N_l^{\amb}\). The intrinsic construction
depends on the abstract scheme \(Z\) alone. Let \(N\) be the maximum
geometric fiber length. If the ambient ideal at threshold \(N-j+1\)
is \(I^j\), the intrinsic ideal is \(J^j\). Viewed in \(\Y\), the latter
defines the ideal \(I^j+K\). Thus there are two questions. How long do
the minors generate the powers \(I^j\)? At what order do image equations
begin to change these neighborhoods?

\subsection{The realization theorem}
A pair \((\ell,a)\) specifies the row length and the chosen degree. An
exponent on such a pair denotes the number of labelled copies.

\begin{theorem}[Prescribed torsion]\label{thm:main}
Let \(q\ge3\) be an integer, put \(p=2q+1\), and take an integer
\(u\ge\lceil(p+2)(q-1)/(q-2)\rceil\). Use the profile
\begin{equation}\label{eq:profile}
 (p,2)^u,\quad (p+1,2)^{(q-2)u},\quad (p+1,3)^u,\quad (p+1,1).
\end{equation}
Thus \(m=pu+1\). Set
\[
 t=(p-2)u-3,\qquad \kappa=(q+2)(u-1)+1,\qquad e=D+m-1.
\]
The total-collision fiber on the integral line is finite free over
\(\Z\) of rank \(N\), independent of the characteristic. This rank is
given by the finite rule of Theorem~\ref{thm:window}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over the integral line and on every curve as above,
\(\Delta\) is a copy of the base curve and
\begin{equation}\label{eq:mainpowers}
 \Fitt_{N-j}(\pi_*\OO_{\X})=I^j,\qquad
 \Fitt_{N-j}(M)=J^j\qquad(1\le j\le t).
\end{equation}
In particular \(N_N=\Delta\), and every off-diagonal fiber has length at
most \(N-t\).
\item Inside \(\Y\) the neighborhoods in \eqref{eq:mainpowers} agree for
\(j\le q\) and first differ for \(j=q+1\). On the integral line the
ambient neighborhoods are flat over \(\Z\). Writing \(u_0\) for the
coordinate of \(\Delta\), the full integer torsion of the coordinate
ring of the intrinsic stratum \(N_{N-q}\) is
\begin{equation}\label{eq:torsion}
 \Tors(\OO_Z/J^{q+1})=\Tors(J^q/J^{q+1})
 \ \simeq\ \bigoplus_{T=1}^{\kappa-1}
             \big(\Z/(q/\gcd(q,T))\big)[u_0].
\end{equation}
Here and below a summand modulo \(1\) is zero. With the centered total
coefficients of \eqref{eq:center}, the class
\(\bW_m^{\,q-1}\bW_{m-1}\) has exact order \(q\).
\item Over a field let \(P=1\) in characteristic zero and let
\(P=\lambda^{v_\lambda(q)}\) in characteristic \(\lambda>0\). Along
\(\Delta\) the successive quotients \(J^h/J^{h+1}\), for \(0\le h\le q\),
are locally free of ranks
\begin{equation}\label{eq:rankmain}
 \binom{e+h-1}{h}-\ind_{h=q}\left\lceil\frac{\kappa}{P}\right\rceil .
\end{equation}
The field calculation uses the actual reduced image in that field.
On the line it agrees through this neighborhood with reduction of the
integral equations.
\end{enumerate}
\end{theorem}

For example, take \(q=3\) and \(u=18\). The \(55\) rows have lengths
\(7,8\), with \(m=127,\ n=295,\ e=548,\ t=87\). The first three
neighborhoods agree. In the fourth, the rank in degree three changes
from \(27\,578\,014\) to \(27\,578\,071\) in characteristic \(3\).
There are precisely \(57\) copies of \((\Z/3)[u_0]\) in
\eqref{eq:torsion}. The integer \(N\) stays fixed. This example
distinguishes torsion of an intrinsic stratum from torsion of a fiber
of \(\nu\).

\begin{cor}\label{cor:groups}
For every nonzero finite abelian group \(G\) there is a profile of the
form \eqref{eq:profile} for which \(G\otimes_{\Z}\Z[u_0]\) is a direct
summand of the torsion module in \eqref{eq:torsion}. The primes of
nonflatness of this stratum are exactly those dividing \(|G|\).
\end{cor}
\begin{proof}
Write \(G=\bigoplus_{\alpha=1}^r\Z/d_\alpha\) with \(d_\alpha>1\).
Take \(q\) to be the exponent of \(G\), replacing \(2\) by \(4\) if
necessary. The distinct integers
\(T_\alpha=q/d_\alpha+(\alpha-1)q\) are less than \(\kappa\) for large
\(u\). The corresponding summands have exponents \(d_\alpha\). Every summand
is killed by \(q\), and \(T=1\) gives exponent \(q\). Flatness over a localization
of \(\Z\) is equivalent to torsion-freeness there.
\end{proof}

\subsection{Two general results and a sharp small example}
For \emph{every} profile the least order of a nonzero image equation at
total collision, in the specified single-total-column ambient space, is
\begin{equation}\label{eq:qzero}
 q_0=1+\min\left\{\left\lfloor\frac{\sum_i b'_i}{m}\right\rfloor,
                         \min_i b'_i\right\},\qquad
 b'_i=\min(b_i,m-a_i).
\end{equation}
We give a general sufficient condition for consecutive powers of the
collision ideal, and show that any profile can be enlarged to satisfy it
for an arbitrarily long prescribed range. Formula \eqref{eq:qzero} applies to the original profile.
The enlargement changes the map.

For four rows \((2,1)\) and four rows \((3,1)\), the two largest lengths
are \(149,148\). The corresponding ideals are \(I_\Delta\) and
\(I_\Delta I_T\) for an explicit surface \(T\simeq C^2\). The second
stratum has a square-zero ideal of rank \(26\) along \(\Delta\).
We compute the full minors in Section~\ref{sec:eight}. Even three rows of
lengths \(2,3,2\) show that successive products of reduced ideals do not
give a general formula. Section~\ref{sec:branches} gives a criterion on
the simple-root locus and realizes every nilpotence index there.

\subsection{Relation to earlier work}
Spink and Tseng \cite[Theorems 1.3$'$, 1.4 and Section 7]{ST}
describe colored incidence strata over \(\C\). Take weights \(e_i+e_*\)
and \(e_i\) with multiplicities \(a_i\) and \(b_i\), respectively.
Their normalization map is precisely \eqref{eq:map} in this setting.
Their branch criterion concerns decompositions of the weight at each
point. Their Example~2.3 concerns a family in which the weights vary.
Here the weights are fixed, and the lengths include the local algebras
on the individual branches.

Kleiman, Lipman and Ulrich \cite[Section 1.1 and Proposition (3.2)]{KLU}
define the target multiple-point schemes by the same Fitting ideals.
They also distinguish the image from the first multiple-point scheme.
Their Theorem~(3.5) assumes that the map is locally of flat
dimension one and curvilinear. These conditions fail in our main
examples. The ambient codimension is \(m\), and the fiber tangent
space can have dimension greater than one.
For prescribed bases, Skjelnes and St{\aa}hl
\cite[Theorem 2.10, Proposition 5.7 and Example 5.9]{SS} give
Fitting equations for Hilbert charts and a commutator description.
Our minors are taken in a fixed finite presentation along a collision
curve. The power theorem in
\cite[Theorem A]{Chau} fixes the minor size and goes far out in an
infinite minimal free resolution over specified singular local rings.

We use the exterior-power correspondence of
Muthiah, Weekes and Yacobi \cite[Section 6]{MWY} and the
standard bases of Kreiman, Lakshmibai, Magyar and Weyman
\cite[Theorems 1--2 and Proposition 3]{KLMW}. In our earlier work
\cite[Theorem 1.1(3), (2.2) and Lemma 2.3]{LiuLiu261213134}, we identified
the total-collision algebra, as a module, with the summand of fixed
occupation in degree one of the homogeneous shuffle quotient.
For Jordan block lengths differing by at most one, the degreewise
integral freeness proved there implies freeness of this summand.
Appendix~\ref{sec:window} gives a direct proof with an explicit homogeneous
Schur basis selected by two boundary conditions. Its cardinality gives
the same Fitting index in every characteristic.

The primary decomposition used on the
simple-root locus follows directly from Conca and Herzog
\cite[Lemma 3.2]{CH} by adjoining one variable. The questions addressed
here concern which powers occur for the normalization itself, which
equations survive restriction to the image, and the full lattice in
the first degree where this restriction is visible.

\subsection{Why an exact lattice is needed}
The arithmetic can already be seen in one coefficient. On a
translation slice over the integers, division of the product of all row polynomials
by the total polynomial gives an equation with lowest term
\((-1)^q q w_m^{q-1}w_{m-1}\) for the profiles in \eqref{eq:profile}.
This only shows that the class is killed by \(q\) in the appropriate
truncation. In characteristics dividing \(q\) this term vanishes, and
Section~\ref{sec:lattice} determines the relations directly over the field.
To prove its exact order we must rule out every other
equation with a smaller coefficient. We do this by moving to a point
where the branches are coordinate subspaces. Pure total-column
variations locate the possible poles of an interpolation formula.
A variation in a single row removes the integer denominators. Finally
the minors in Section~\ref{sec:minors} identify the truncation with
a Fitting stratum of the normalization.

\section{The finite map and its local models}\label{sec:local}
\subsection{Normalization and collision}
\begin{prop}\label{prop:norm}
The map \(\pi\) is finite and \(\nu\) is the normalization. These
statements hold also for the integral affine line. Over a field, \(Z\)
is geometrically integral. If the characteristic is \(\lambda>0\), let
\(Q\) be the largest power of \(\lambda\) dividing \(m\) and every
\(\ell_i\). In characteristic zero set \(Q=1\). The map \(C\to\Delta\)
identifies \(\Delta\) with the target \(C^{[Q]}\) of the relative
\(Q\)-power Frobenius, with the identity convention for \(Q=1\).
\end{prop}
\begin{proof}
Each row addition is the finite map between the quotients by
\(S_{a_i}\times S_{b_i}\) and \(S_{\ell_i}\). Adding the total column
amounts to a closed graph followed by a finite base change. On the open
set of pairwise disjoint simple row divisors the row choices are finite
\'etale. Their totals distinguish them geometrically. The function
field of the source is separable over the field of the rows, hence over
the image field. The generic geometric fiber has one point, so the
extension has degree one. The source is normal since symmetric powers
of a smooth curve are smooth. Over the integral line the source is
affine space and the same generic argument applies. The kernel defining
the image commutes with flat extension of the ground field, and the
source is geometrically integral.

On an affine open with coordinate ring \(B\), the diagonal restriction
of a symmetric tensor orbit sum of degree \(d\) is a product of powers
of its factors times a multinomial coefficient. When \(Q\mid d\),
the coefficient is zero in the field unless all multiplicities are
divisible by \(Q\), by expanding a \(Q\)-th power. Conversely choose
\(d\) among the recorded degrees with \(d/Q\) nonzero in the field.
The elementary tensor sum with \(Q\) entries \(f\) and the rest \(1\)
restricts to \(\binom dQ f^Q\), with invertible coefficient. The image
algebra is exactly \(k B^Q\), where \(k\) is the ground field.
Relative Frobenius on a smooth curve is faithfully flat, so its
comorphism identifies the twisted algebra with this subalgebra.
The computation glues on affine opens. In particular no perfection
assumption on the ground field is implicit.
\end{proof}

\begin{remark}\label{rem:twist}
Even the diagonal need not commute with reduction of the integral
model. For one row \((\ell,a)=(4,2)\) on the line the diagonal
coefficients of \((X+u)^4,(X+u)^2\) generate
\(\Z[2u,u^2]\simeq\Z[x,y]/(x^2-4y)\). Indeed the even and odd powers
of \(u\) separate the two summands \(\Z[y]\) and \(x\Z[y]\).
Reduction modulo two leaves \(x^2=0\), whereas the actual image
in characteristic two has \(x=0\).
\end{remark}

\subsection{Coefficient rings}
Use a variable \(X\) on the line and a ground ring \(k\) equal to a
field or \(\Z\). The polynomials
\[
 F_i=X^{\ell_i}+\sum_{d=1}^{\ell_i}c_{i,d}X^{\ell_i-d},
 \qquad F=X^m+\sum_{d=1}^{m}w_d X^{m-d}
\]
are universal. Set \(A=k[c_{i,d},w_d]\), \(\mm=(c_{i,d},w_d)\).
With \(P_i,Q_i\) monic of degrees \(a_i,b_i\), the source algebra is
\begin{equation}\label{eq:algebras}
 S=A[\text{coefficients of }P_i,Q_i]/
         (P_iQ_i=F_i,\ \prod_i P_i=F),\qquad R=S/\mm S .
\end{equation}
An equality of polynomials imposes all coefficient equations.
Eliminating the target variables identifies \(S\) with a polynomial
ring over \(k\). Thus \(K=\ker(A\to S)\). A coefficient in position
\(d\) has weight \(d\), whereas its ordinary degree in \(A\) is one.
For a monic polynomial \(H\) use \(H^\vee(z)=z^{\deg H}H(1/z)\).

When \((m,\ell_i:i)\) generates the unit ideal, take \(u_0\) to be
a linear combination of \(w_1,c_{i,1}\) whose value on
\(F=(X+u)^m,\ F_i=(X+u)^{\ell_i}\) is \(u\). In
\eqref{eq:profile} take any long first coefficient minus a short one.
Write
\begin{equation}\label{eq:center}
 F(X-u_0)=X^m+\sum_{d=1}^{m}\bW_d X^{m-d}.
\end{equation}
Translation by \(-u_0\) on all polynomials, including the factors,
splits the map as the identity on the \(u_0\)-line times its restriction
to \(u_0=0\). Indeed the inverse translates by \(u_0\). Consequently
\(K\) is extended from the slice. Complete \(u_0\) to a basis in
weight one and center the remaining coefficients. This gives
\(A=k[u_0,z_1,\ldots,z_{D+m-1}]\) with \(I=(z_1,\ldots,z_{D+m-1})\).
All these changes preserve weight.

\begin{lemma}[Monic factorizations]\label{lem:schur}
For an arbitrary monic polynomial of degree \(a+b\) over a ring, its
universal factorization into monic factors of degrees \(a,b\) is free
over the ring on the Schur functions \(s_\mu\) of the roots of the
first factor, with \(\mu\subseteq (b^a)\). For \(X^{a+b}\) this is a
graded basis with degrees \(|\mu|\).
\end{lemma}
\begin{proof}
It suffices to work over the universal integer coefficient ring with
reciprocal polynomial \(1+f_1z+\cdots+f_{a+b}z^{a+b}\). Write the first
factor in reverse as \(\prod_{x\in U}(1-xz)\). We work in the symmetric
polynomial ring on the formal alphabet \(U\) of size \(a\).
Eliminating the other factor gives
\(h_j(U)+\sum_{s\ge1}f_s h_{j-s}(U)=0\) for \(j>b\), where
\(h_j\) is complete symmetric, \(h_0=1\), and missing terms are zero.
Coefficients beyond \(a+b\) follow by the recurrence, or directly from
the formal quotient. In the Jacobi--Trudi determinant for a partition
of width \(>b\), every first-row index exceeds \(b\). Substitution
reduces the degree in \(U\), proving spanning by induction. Over a
splitting field of the generic polynomial there are
\(\binom{a+b}{a}\) distinct choices. This is the number of proposed
generators. Any integral relation would persist over the fraction
field, so these generators are a basis. Specialization proves the
claim over every ring.
\end{proof}

Let \(U_i\) denote the chosen alphabets. An immediate consequence is
\begin{equation}\label{eq:R}
 R=\left(\bigotimes_i k[U_i]^{S_{a_i}}\right)
 \Big/\big(h_j(U_i):j>b_i,\ e_d(\textstyle\bigcup U_i):d>0\big),
\end{equation}
where \(e_d\) is elementary symmetric. Before imposing the total
column the row algebra is free over the row parameters of rank
\(g=\prod_i\binom{\ell_i}{a_i}\). If \(T_d\) is multiplication on this
basis by the \(d\)-th coefficient of \(\prod_iP_i\), then
\begin{equation}\label{eq:matrix}
 [\,w_1\,1_g-T_1\mid\cdots\mid w_m\,1_g-T_m\,]
\end{equation}
presents \(S\) over \(A\). Indeed the operators commute and these
relations reduce every polynomial vector to a constant in the \(w_d\).
Successive elimination also shows that the Koszul complex of these
endomorphisms is a free resolution because at each step the next operator is
monic in a fresh variable, hence injective on the preceding quotient.

\subsection{Splitting at the support}
Work over an algebraic closure. At a given target point let \(d_{iz}\)
be the multiplicity of \(z\) in row \(i\) and \(m_z\) its multiplicity
in the total. The geometric preimages correspond to the tables
\begin{equation}\label{eq:tables}
 0\le c_{iz}\le d_{iz},\qquad \sum_z c_{iz}=a_i,\qquad
                         \sum_i c_{iz}=m_z .
\end{equation}
For a local list of degrees \(d\) and choices \(c\), let \(R(d,c)\)
denote the zero algebra in \eqref{eq:algebras}, allowing empty and
full choices. At a point of the target the fiber length is exactly
\begin{equation}\label{eq:length}
                  \sum_{c}\prod_z\dim_k R(d_{\bullet z},c_{\bullet z}).
\end{equation}
In this formula the algebraically closed field is denoted again by
\(k\). A full or empty choice contributes a fixed factor and can be
canceled in the zero algebra.

Here is a local justification that also applies to the ideals. Choose
one uniformizer per support point, common to all its occurrences.
In the ordered product of curves, completion at the lifts of a divisor
gives the product of the corresponding power series rings. Taking
invariants commutes with flat completion, since invariants are a kernel
of differences. The group permutes the lifts transitively, so one takes
invariants for the stabilizer at one lift. These are power series in
elementary symmetric functions within each group, by homogeneous
expansion. Addition becomes multiplication of monic polynomials within
each group. The completed finite direct image is the direct sum over
\eqref{eq:tables} of the completed tensor products over \(z\) of the
corresponding local factorization algebras. In this description the
row \emph{parameters} of full and empty choices are retained. Taking
residue algebras gives \eqref{eq:length}.

Assigning distinct scalars on the line to the various support points
therefore identifies the completed maps, their kernels and their
Fitting ideals. This proves the transfer of local ideal equalities by
faithfully flat descent. For the reduced diagonal use
Proposition~\ref{prop:norm}, or the same parameter calculation with
the common \(Q\)-th power. Over the line, homogeneous lifts of a basis
of \(R\) generate \(S\) by induction on weight. It follows that
\(N=\dim_k R\) is the maximum length, attained at total collision.
For fixed data \eqref{eq:length} is also a finite test for the second
distinct positive length and its equality types. Up to permutation the
columns range over a finite set, and distinct support
points exist over the algebraic closure. At each threshold the ambient ideal
is generated by the minors of size \(g-l+1\) in \eqref{eq:matrix}.
Adding \(K\) gives the preimage of the intrinsic ideal in the ambient ring.

At the branch \(c\) the relative tangent dimension is
\[
 \sum_{z,d\ge1}
 \left(\#\{i:\min(c_{iz},d_{iz}-c_{iz})\ge d\}-1\right)_+ ,
\]
where the sum runs over support points and positive \(d\), and
\(x_+=\max(x,0)\). Linearizing a row at the pure powers leaves one
coefficient in position \(d\) precisely when both factors have it.
The total imposes that the surviving coefficients sum to zero.
In particular the relative tangent dimension at the eight-row total
collision is seven.

\section{Producing powers by graded minors}\label{sec:minors}
We work over a field or over \(\Z\). In the latter case suppose
throughout this section that \(R\) is free over \(\Z\). Suppose also
that the coordinate \(u_0\) of Section~\ref{sec:local} exists.
Let \(W\) be the space of linear parts of \(I\) at the origin, with
weight pieces \(W_d\). Here a space over \(\Z\) means a module, and
spanning over \(\Z\) always means integral spanning. In weight one
\(W_1\) annihilates the vector \(((\ell_i)_i,m)\). In larger weights
\(W_d\) is the full space of parameters of weight \(d\).

\begin{theorem}[A sufficient condition for an interval of powers]\label{thm:powers}
Assume \(\ell_i\le m\) for all \(i\). A choice consists of a nonempty
row set \(B\) and pairwise disjoint sets \(H_i\) outside \(B\), one
for each \(i\in B\), such that
\[
 a=\sum_{i\in B}a_i,\quad b=\sum_{i\in B}b_i,\quad L=a+b\le m,
 \qquad \sum_{j\in H_i}a_j=b_i,\quad \ell_j\ge\ell_i\quad(j\in H_i).
\]
For \(m-L+1\le d\le m\) put
\begin{align*}
 L_{B,d}&=w_d-\sum_{i\in B}c_{i,d},&
 s_{B,d}&=\max(0,m-d-a+1),\\
 D_B&=\sum_{i\in B}\left(a_i b_i+
          \sum_{\{j,h\}\subset H_i}a_j a_h\right).
\end{align*}
Missing coefficients are zero, and the inner sum is over unordered
pairs. For each weight \(1\le d\le m\) suppose we have choices whose
\(L_{B,d}\) span \(W_d\). Suppose all their intervals
\([s_{B,d},D_B]\) contain a common set of \(t\) distinct integers.
Then, for \(1\le j\le t\),
\[
             \Fitt_{N-j,A}(S)=I^j,\qquad
             \Fitt_{N-j,A/K}(S)=J^j.
\]
One may replace each lower endpoint by \(b\).
\end{theorem}

\subsection{Linear parts of actual relations}
Lift a homogeneous basis of \(R\) to homogeneous polynomials in the
factor coefficients. This gives a graded surjection \(V\to S\) from
a free \(A\)-module with \(N\) shifted generators. Its kernel
\(\mathcal L\) lies in \(\mm V\). On the collision line translation
identifies the algebra with \(R[u_0]\), and the lifted basis changes
by a unitriangular matrix in order of degree. Hence
\(\mathcal L\subset IV\), giving one inclusion for all the minors.

The image of \(\mathcal L\) in
\(\mm V/\mm^2 V=R\otimes_k(\mm/\mm^2)\) is closed under multiplication
by \(R\). Indeed multiplication in \(S\) lifts, generator by generator,
to an endomorphism of \(V\) preserving the kernel. A vector whose image
lies in \(\mm^2S\) can be corrected by a vector in \(\mm^2V\).
Consequently a relation computed to first order in \(S\) provides the
linear part of an actual relation. Both operations may be performed
homogeneously.

Divide \(F\) by \(\prod_{i\in B}F_i\). The remainder is divisible by
\(P_B=\prod_{i\in B}P_i\) in \(S[X]\). In the first division the
linear terms below degree \(L\) in \(X\) are the coefficient
differences \(L_{B,d}\). Since the remainder has no constant part in
the parameters, the second division may use the reduction \(P_B^0\)
of \(P_B\) in \(R[X]\). For \(0\le v<a\) this produces a column
\begin{equation}\label{eq:remainder}
  \sum_{d=m-L+1}^{m} L_{B,d}
       [X^v](X^{m-d}\bmod P_B^0).
\end{equation}
Its total weight is \(m-v\). For a desired \(d\) take
\(v=\min(a-1,m-d)\). The coefficient of \(L_{B,d}\) is
\(h_s(U_B)\), where \(U_B=\bigcup_{i\in B}U_i\) and \(s=s_{B,d}\).
For \(v=a-1\) this follows by the recurrence for the leading
remainder coefficient. Otherwise the coefficient is \(1\).
In particular \(0\le s\le b\). At any fixed degree in \(R\) only
one parameter weight can occur.

\subsection{A unit in each required degree}
For each \(i\in B\) factor \(X^{\ell_i}\) successively into monic
factors of degrees \(a_i\) and \((a_j)_{j\in H_i}\). Use these as the
chosen factors of the indicated rows, and put \(P_j=X^{a_j}\) for
unused rows. Every external factor divides \(X^{\ell_j}\), and the
total product is \(X^m\). Thus \(R\) surjects onto the tensor product
of these factorization rings. By Lemma~\ref{lem:schur} the first choices
give rectangles \(a_i\times b_i\). Splitting the complementary factors
gives a free relative basis with a member in every degree from zero to
\[
                   f_B=\sum_{i\in B}\sum_{\{j,h\}\subset H_i}a_j a_h.
\]
Indeed the successive rectangular areas add to \(f_B\), and each
rectangle has a partition of every intermediate size.

Fix \(s\le r\le D_B\). Distribute \(s=\sum s_i\) with
\(0\le s_i\le b_i\), then choose \(s_i\le r_i\le a_i b_i\) and
\(0\le v'\le f_B\) with \(r=\sum r_i+v'\). Fill the \(i\)-th rectangle
by rows to area \(r_i\), obtaining \(\lambda_i\) of width at least \(s_i\).
Delete the bottom boxes of its rightmost \(s_i\) nonempty columns
to get \(\mu_i\). In
\[
       h_s(U_B)\prod_i s_{\mu_i}(U_i)
       =\sum_{\sum t_i=s}\prod_i h_{t_i}(U_i)s_{\mu_i}(U_i)
\]
the coefficient of \(\prod_i s_{\lambda_i}\) is one. The block degrees
force \(t_i=s_i\), and the horizontal-strip Pieri rule
\cite[Section 2.4]{Tam} supplies the coefficient. Terms outside a
rectangle vanish by Jacobi--Trudi. Multiplying by a relative basis
element of degree \(v'\) still gives a unit coordinate, by relative
freeness. Lift the product of the Schur multipliers and the relative basis element, of degree \(r-s\), to \(R\). We have produced a column of
total weight \(r+d\) whose linear part on a suitable functional of
degree \(r\) is exactly \(L_{B,d}\).

\subsection{Removing the other permutations}
Choose \(j\) target forms, with repetitions allowed, in weights
\(d_1\le\cdots\le d_j\). Pair them with distinct common degrees
\(r_1<\cdots<r_j\). The determinant on the preceding columns and
row functionals is a linear combination of actual \(j\)-minors, by
multilinearity. Its ordinary degree \(j\) part has the required product
as diagonal term. For a nonidentity permutation \(\sigma\), the
nonzero factors of any other product have weights
\(d'_i=d_i+r_i-r_{\sigma(i)}\). Thus
\begin{equation}\label{eq:sorting}
 \sum_i(d'_i)^2-\sum_i d_i^2
       =2\sum_i(d_i+r_i)(r_i-r_{\sigma(i)})>0 .
\end{equation}
Both sequences \(d_i+r_i\) and \(r_i\) are strictly increasing, so the
strict rearrangement inequality applies even when some \(d_i\) agree.
All factors belong to the corresponding \(W_{d'_i}\). Expand them in
the specified spanning sets and induct downwards on the sum of squared
weights, bounded by \(jm^2\). This proves that the initial minors span
every product in \(\Sym^j W\).

In the centered coordinates,
\(I^j\cap\mm^{j+1}=\mm I^j\). The quotient of \(I^j\) by the ideal of
minors is therefore equal to its own product by \(\mm\). A least
nonzero weight would be impossible. This proves the ambient equality
and base change gives the intrinsic one, completing the proof of
Theorem~\ref{thm:powers}. Whenever the translation splitting exists, the same argument shows
that equality in the ambient
space is equivalent to the degree \(j\) initial minors spanning
\(\Sym^j W\). For the intrinsic equality take the quotient of this
space by the degree \(j\) initial forms of slice equations in
\(K\cap I^j\). Indeed these are precisely the additional relations
modulo \(\mm I^j\) on the slice.

\subsection{Enlarging an arbitrary profile}
\begin{cor}\label{cor:enlarge}
Given any profile and any integer \(t\ge1\), one can adjoin finitely
many labelled rows of chosen degree one so that the conclusion of
Theorem~\ref{thm:powers} holds over every field for \(1\le j\le t\),
with the maximum length of the enlarged profile in that field.
\end{cor}
\begin{proof}
Let the original set \(O\) have \(s\) rows, put \(b_*=\sum_O b_i\)
and \(M_*=\max(3,\max_O\ell_i)\). Adjoin one copy \(h_i\) of the
length of each original row, and respectively
\(3M_*+s+17,\ 4,\ b_*+M_*+6\) rows of lengths \(2,3,M_*\).
All new choices have degree one. Keep the three groups distinct.
Put \(x=s+2M_*+12\). Take all original rows in \(B\) and let the counts
of designated rows of lengths two and three range over
\[
               (x,1),\quad(x-3,3),\quad(x-2,2).
\]
The three totals \(L\) are \(m,m,m-1\) for the new \(m\). Give the
original and the selected three-rows their external rows from the
\(M_*\)-group, using at most \(b_*+6\). Each selected two-row needs
one remaining unselected row. The totals ensure the required counts.

Allow all same-group exchanges. Modulo the forms so obtained the
two- and three-row coefficients of a fixed weight become \(g,h\),
respectively, with absent coefficients set to zero. The first two
choices give \(3g=2h\). In weights at least two the third gives
\(2g=h\), so both vanish. In weight one \(g=2c,h=3c\) with \(c=h-g\).
Insert any \(h_i\) or designated \(M_*\)-row of length \(l\) into the
first choice, deleting \(r\) two-rows and \(\epsilon\) three-rows
where \(l=2r+3\epsilon,\ \epsilon\in\{0,1\}\). At least
\(b_*+M_*+5\) designated long rows remain outside, enough for
the original rows, the inserted row and the remaining three-row.
Comparison fixes that row's coefficient to \(lc\) in weight one and
zero otherwise. Finally replace each original \(i\) in turn by \(h_i\)
in the first choice. Give \(h_i\) the original \(i\) and \(b_i-1\)
external long rows. Here \(a_i+(b_i-1)=\ell_i-1\), and each still unassigned row has chosen degree one. Thus original and copy coefficients agree.
The total coefficient is now forced, proving integral spanning.

For each of these finitely many choices retain one allocation. Add
\(3v\) further three-rows of chosen degree one. Include any \(v\)
of them in each choice, and allocate the other \(2v\) in pairs.
All new three-rows and the original designated three-rows are
interchangeable, since the chosen degrees agree. Modulo their
differences this replaces \(w_d\) by \(w_d-vh\) in the old argument.
For a new larger weight the full choice gives \(w_d\) directly.
The interval \([b,D_B]\) for each old choice becomes
\([b+2v,D_B+3v]\). Taking
\(v\ge\max(1,t-1+\max_B b-\min_B D_B)\) gives the desired overlap.
\end{proof}

\section{The order of the first equation}\label{sec:order}
We now study \(K\) independently of the minors. All profiles are
allowed and the ground field is arbitrary.
\begin{theorem}\label{thm:order}
On the line, \(\max\{j:K\subseteq\mm^j\}=q_0\), with \(q_0\) as in
\eqref{eq:qzero}. On every curve,
\[
                       K\subseteq I^j\quad\Longleftrightarrow\quad j\le q_0 .
\]
\end{theorem}

\subsection{Two upper bounds}
Put \(C_i=F_i^\vee,\ W=F^\vee\), with the variable \(z\) suppressed.
The identity
\[
                    C_i/W=Q_i^\vee/\prod_{j\ne i}P_j^\vee
\]
gives a bounded denominator relation. Take this ratio or its reciprocal
so that the right numerator and denominator have degree bounds
\(d=\max(b_i,m-a_i)\) and \(h=b'_i\), respectively. Write the left
side as \(\sum_{j\ge0}u_j z^j\). Then
\[
                    \det(u_{d+1+v-w})_{0\le v,w\le h}\in K.
\]
The denominator coefficients, starting with \(1\), give a kernel
vector. All indices are positive. Retain just coefficient \(d+1\)
of the numerator on the left, which exists since its degree bound is
\(d+a_i\). The matrix becomes that variable times the identity, so
the order is \(h+1\).

For the second bound write \(s=\sum b'_i\), \(H=\{i:\ell_i>m\}\),
\(E=\sum_i(\ell_i-m)_+=n-s\), and \(Q=1+\lfloor s/m\rfloor\).
Then \(s=\sum_i\min(\ell_i,m)-m\) implies \(Q\ge |H|\).
The equation
\[
                 [z^{Qm+E}]\prod_i C_i/W\in K
\]
follows since the quotient equals \(\prod_iQ_i^\vee\) of degree at
most \(n<Qm+E\). A term of ordinary degree \(<Q\) has weight at most
\((Q-1)m+E\). The degree \(Q\) part contains
\(\prod_{i\in H}c_{i,\ell_i}(-w_m)^{Q-|H|}\) with unit coefficient.
Together the two bounds give order at most \(q_0\).

\subsection{A graph with prescribed row capacities}
Consider a simple bipartite graph on the rows and \(m\) columns. A
matching here uses \(a_i\) edges at row \(i\) and one at each column.
Write \(\Gamma(S)\) for the neighboring columns of a row set \(S\)
and \(a(S)=\sum_{i\in S}a_i\). We use the expansion inequality
\begin{equation}\label{eq:exp}
       |\Gamma(S)|\ge\min(m,a(S)+r)\qquad(\varnothing\ne S).
\end{equation}
After replacing a row by \(a_i\) vertices with identical neighborhoods,
this is the usual \(r\)-elementary expansion condition
\cite[Section 5]{BF}. We must control the degrees in the original
graph, keeping those neighborhoods identical in the replicated graph.

\begin{lemma}\label{lem:balance}
Given \(r\le f_i\le m-a_i\), \(r\ge1\), one can impose row degrees
\(a_i+f_i\) and \eqref{eq:exp} in each of the following two situations.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\sum f_i=rm\), all column degrees can be \(r+1\).
\item If \(\sum_i(a_i+f_i)=rm+c\), \(0\le c<m\), and fewer than
\(r-1\) rows have \(a_i=1\), all column degrees can be \(r\) or \(r+1\).
\end{enumerate}
\end{lemma}
\begin{proof}
Arrange the columns on a circle, partitioned into consecutive blocks of
sizes \(a_i\). Join row \(i\) to its block and the next \(r\) columns,
then add arbitrary edges to meet its degree. For any set of blocks the
gaps of lengths \(v\) following its components gain \(\min(v,r)\)
columns each. This proves \eqref{eq:exp}.

If the degrees differ by at least two, let \(x,y\) be a highest and a
lowest column, with incident row sets \(H,L\). A move replaces \(ix\)
by \(iy\) for some \(i\in H\setminus L\). Failure of that move
gives a tight set \(S_i\) in \eqref{eq:exp} containing \(i\), meeting
\(H\) only in \(i\), and meeting \(L\setminus H\). Indeed one must
lose \(x\) without gaining \(y\).

For any two distinct failed moves the complement of \(S_i\cup S_j\)
contains at least \(|H|-2\) rows. In (a), \(|H|\ge r+2\). In (b),
\(|H|\ge r+1\), and any \(r-1\) rows have total demand at least \(r\).
Thus the truncation by \(m\) is inactive for the union and all its
nonempty subsets. If \(S_i,S_j\) intersect, submodularity of the
neighborhood size and additivity of the demand force
\[
                 \Gamma(S_i)\cap\Gamma(S_j)=\Gamma(S_i\cap S_j).
\]
But \(x\) lies only on the left. Hence the failed sets are pairwise
disjoint. If all moves failed they would require at least
\(|H\setminus L|\) distinct members of \(L\setminus H\), impossible.
Each successful move decreases the sum of squared degrees. At
termination the average gives the assertions.
\end{proof}

\subsection{From edge deletion to order of vanishing}
Put \(r=q_0-1\). There is nothing left to prove for the lower bound
if \(r=0\). Otherwise choose \(r\le f_i\le b'_i\) with \(\sum f_i=rm\),
possible since the number of rows is at most \(m\) and \(s\ge rm\).
Use Lemma~\ref{lem:balance}(a). Deleting any \(r\) edges still leaves
a matching. In fact Hall's criterion on replicated rows is exactly
\(|\Gamma(S)|\ge a(S)\) for all \(S\). If \(v=m-a(S)\ge r\),
violating it requires erasing at least \(r+1\) neighbors. For
\(0\le v<r\), every column has at least \(r+1-v\) edges in \(S\).
One must erase \(v+1\) neighbors, costing at least
\((v+1)(r+1-v)>r\) edges.

Work over an algebraic closure. Use distinct total roots, insert a root
in each incident row, and fill unused places with fresh distinct roots.
The row degrees are at most \(\ell_i\). In ordered root coordinates at
this point retain each total root and replace each incident row root by
its difference \(x_e\) from the corresponding total root. These
differences are independent coordinates. The change to coefficients
is \'etale since all the individual Vandermonde determinants are units.
Each matching \(M'\) gives a family in the image cut out by
\(x_e=0\) for \(e\in M'\). An image equation therefore belongs to the
intersection of these coordinate ideals. Each of its monomials must
meet every matching, so it has order at least \(r+1\) at this point.

The same bound holds at the origin. Indeed take a weight-homogeneous
equation \(H\in K\). If a monomial of multi-index \(\alpha\) occurs in
\(H\), its Hasse derivative \([U^\alpha]H(Y+U)\) is exactly its scalar
coefficient because the differentiation uses the entire weight and every
coordinate has positive weight. For \(|\alpha|\le r\) this derivative
vanishes at the constructed point. This proves the lower bound without
dividing by a factorial.

Finally translation moves the origin to every geometric point of
\(\Delta\) on the line. The reduced diagonal is smooth, even in the
inseparable case. For a smooth subvariety of a smooth ambient space,
vanishing to ordinary order at least \(j\) at every geometric point
of that subvariety implies membership in its \(j\)-th ideal power.
Indeed, induct on \(h<j\) and restrict the degree \(h\) normal
coefficient in \(I^h/I^{h+1}\) to each point. This is a section of
a locally free sheaf on a reduced scheme, and all its values vanish.
Conversely membership gives the pointwise bound. The completed models
of Section~\ref{sec:local} give the same conclusion on \(C\).
This proves Theorem~\ref{thm:order}.

\section{The complete first relation lattice}\label{sec:lattice}
Knowing the order does not say how many equations occur at that order.
In particular a relation divisible by a prime in its lowest degree
could conceivably be replaced by another relation in that characteristic.
We determine the whole space for profiles satisfying
\begin{equation}\label{eq:capacity}
 \begin{gathered}
 \ell_i\le m,\quad n=(q-1)m+c,\quad 0\le c<m,\quad q\ge2,\\
 b_i\ge q\ \text{for every }i,\qquad
                \#\{i:a_i=1\}<q-1 .
 \end{gathered}
\end{equation}
Here \(q_0=q\). Write \(\kappa=m-c\), \(\delta=m-\max_i\ell_i\).
For \(0\le T<\kappa\) put
\begin{equation}\label{eq:LT}
       L_T=\left([z^{qm-T}]\frac{\prod_i F_i^\vee(z)}{F^\vee(z)}
                                  \right)_{\text{ordinary degree }q}.
\end{equation}
The subscript takes the homogeneous part of the indicated ordinary
degree. Denote by \(\mathcal H_q(k)\) the image of \(K\) in
\(\mm^q/\mm^{q+1}\) over the specified ground ring \(k\).
Over \(\Z\) the lower-degree vanishing follows by injection into \(\Q\).

\begin{theorem}\label{thm:lattice}
Under \eqref{eq:capacity}, over every field the nonzero \(L_T\) form
a basis of \(\mathcal H_q(k)\). Its dimension is
\begin{equation}\label{eq:rho}
      \rho_q=\#\{0\le T<\kappa:T\ge\delta\ \text{or}\ P\mid T\},
\end{equation}
where \(P\) is as in Theorem~\ref{thm:main}. Over \(\Z\) one has
\[
 \mathcal H_q(\Z)=\bigoplus_{0\le T<\kappa}\Z L_T,\qquad
 \operatorname{cont}(L_T)=
 \begin{cases}
 q/\gcd(q,T)&T<\delta,\\
 1&T\ge\delta .
 \end{cases}
\]
Content means the positive gcd of the integer coefficients. The
torsion of the degree \(q\) part of the ordinary associated graded
ring of \(A/K\) at the augmentation ideal is therefore
\begin{equation}\label{eq:torsgr}
          \bigoplus_{1\le T<\min(\kappa,\delta)}
                      \Z/(q/\gcd(q,T)).
\end{equation}
\end{theorem}

\subsection{The only minimal obstructions are column stars}
Use Lemma~\ref{lem:balance}(b) with \(r=q,\ f_i=b_i\). Thus every
row is filled and there are \(\kappa\) columns of degree \(q\), called
low columns, and \(c\) of degree \(q+1\). Write \(\mathcal E_0\) for the low
columns in this section. We claim that a set of \(q\) edges meeting
every matching consists of all edges at one low column.

Indeed, for a Hall obstruction at a nonempty row set \(S\), put
\(v=m-a(S)\). If \(v\ge q\), at least \(q+1\) neighbors must be
erased. If \(1\le v<q\), erasing \(v+1\) neighbors costs at least
\((v+1)(q-|S^c|)\). For \(1\le v\le q-2\) this is at least
\((v+1)(q-v)>q\). For \(v=q-1\) we have \(|S^c|\le q-2\) by the
singleton hypothesis. Thus \(S\) must consist of all rows and a
whole low column must have been removed. Conversely every such star
prevents a matching.

\subsection{Taylor forms at an auxiliary configuration}
Give the columns algebraically independent roots \(z_e\). In this
subsection the forward polynomials at the resulting point are
\[
 W(X)=\prod_e(X-z_e),\quad C_i(X)=\prod_{e\in\Gamma(i)}(X-z_e),\quad
 R_i(X)=W(X)/C_i(X).
\]
Dots denote independent variations of the nonleading coefficients.
Let \(H\in K\) be weight-homogeneous of weight \(d\). It suffices to
consider \(q\le d\le qm\), since otherwise the degree \(q\) part at
zero vanishes. Set \(T=qm-d\). The degree \(q\) Taylor term at this
configuration is of the form
\begin{equation}\label{eq:star}
 \sum_{e\in \mathcal E_0}\mu_e
       \prod_{i:e\in\Gamma(i)}\big(\dot W(z_e)-R_i(z_e)\dot C_i(z_e)\big),
 \qquad \mu_e\in k(z_1,\ldots,z_m).
\end{equation}
The coefficients lie in the rational function field of the roots.
Indeed in root differences the only degree \(q\) monomials in the
intersection of the branch ideals are the stars just determined.
There are no lower terms. The linearized root formula
\(\dot z_e=-\dot W(z_e)/W'(z_e)\) and
\(W'(z_e)=R_i(z_e)C_i'(z_e)\) now give \eqref{eq:star}, absorbing
nonzero factors into the \(\mu_e\). The part of this Taylor form of
weight \(d\) in the variations is precisely the degree \(q\) part of
\(H\) at zero. Any factor evaluated at the auxiliary point instead
of varied uses positive weight.

\subsection{Two interpolations}
Set \(M_j=\sum_{e\in \mathcal E_0}\mu_e z_e^j\) for \(j\ge0\).
All coefficients of the Taylor form are polynomials in the roots.
The coefficient of \(\dot w_m^q\) is \(M_0\). For
\(1\le j<\kappa\), that of
\(\dot w_m^{q-P}\dot w_{m-j}^{P}\) is \(\binom qP M_{Pj}\).
The binomial coefficient is nonzero, as is seen in positive
characteristic from \((1+x)^q=(1+x^P)^{q/P}\). In characteristic zero
we take \(P=1\). Inverting the Vandermonde system on \(z_e^P\)
shows that each \(\mu_e\) is homogeneous of degree \(-T\), since
\(M_{Pj}\) has degree \(Pj-T\). Its possible poles are confined to
diagonals of low roots. This step alone permits higher order poles.

For each row \(i\), the coefficient of
\(\dot w_m^{q-1}\dot c_{i,\ell_i-j}\), \(0\le j<\ell_i\), is
\begin{equation}\label{eq:mixed}
                  -\sum_{e\in \mathcal E_0\cap\Gamma(i)}
                         \mu_e R_i(z_e)z_e^j .
\end{equation}
The factor \(q\) is absent because a given row occurs only
once in a star. For a fixed low \(e\) choose an incident row \(i\).
Ordinary Lagrange interpolation on \(\mathcal E_0\cap\Gamma(i)\) uses at most
\(\ell_i\) moments. Its denominator for \(\mu_e R_i(z_e)\) divides
\(\prod_{f\in \mathcal E_0\cap\Gamma(i),\,f\ne e}(z_e-z_f)\). Dividing by
\(R_i(z_e)=\prod_{f\notin\Gamma(i)}(z_e-z_f)\) introduces disjoint
factors. Together with the first interpolation this leaves only
\emph{simple} possible poles of \(\mu_e\) on low diagonals through \(e\).

All \(M_j\) are polynomials. In fact, along \(z_e=z_f\) write
\[
              M_j=z_e^j M_0+\sum_{g\in \mathcal E_0}\mu_g(z_g^j-z_e^j).
\]
The \(e\)-term is zero, the \(f\)-term loses its simple pole, and
every other term is regular there. Unique factorization removes all
denominators. By degree, \(M_j=0\) for \(j<T\) and \(M_T\in k\).
If \(T\ge\kappa\), the first \(\kappa\) ordinary moments vanish, so
all the \(\mu_e\) vanish.

\subsection{Returning to the origin}
For \(T<\kappa\) consider a monomial of weight \(qm-T\) in the
variations. Two copies from the same row give zero in
\eqref{eq:star}. Otherwise let \(S'\) be its set of rows, \(j_i\)
their chosen coefficient positions, and \(\beta_j\) the multiplicities
of total-column positions. Apart from the sign \((-1)^{|S'|}\) and
the multinomial coefficient for the remaining \(q-|S'|\) factors,
the coefficient in \eqref{eq:star} is the functional
\(\sum_e\mu_e\operatorname{ev}_{z_e}\) applied to
\[
 X^{\sum_j(m-j)\beta_j+\sum_{i\in S'}(\ell_i-j_i)}
                                      \prod_{i\in S'}R_i(X).
\]
This polynomial is monic of degree \(T\). A missing incidence makes
its value zero automatically. The functional therefore returns \(M_T\).
Expansion of the reciprocal in \eqref{eq:LT} has the same multinomial
coefficient and sign \((-1)^{q-|S'|}\). Hence the initial form is
\((-1)^qM_T L_T\). Conversely \(qm-T>n\) for \(T<\kappa\), so the
untruncated quotient coefficient is an actual equation. Different
\(T\)'s have different weights.

If \(T\ge\delta\), choose a longest row \(i\). Then the monomial
\(c_{i,m-T}(-w_m)^{q-1}\) has unit coefficient. When \(T<\delta\)
only total-column variables can occur. In characteristic \(\lambda\)
the relevant power is a \(P\)-th power, so \(P\mid T\) is necessary.
It suffices by the monomial \(w_m^q\) for \(T=0\), and otherwise by
\(w_m^{q-P}w_{m-T/P}^P\). This proves \eqref{eq:rho} in the actual
field image.

\subsection{The integer lattice}
Start with an integer equation and perform the argument over \(\Q\).
The mixed moments \eqref{eq:mixed} have integer polynomial entries.
The second interpolation places every \(\mu_e\), and hence \(M_T\),
in the localization of \(\Z[z_1,\ldots,z_m]\) at products of root
differences. Its intersection with \(\Q\) is \(\Z\) because no prime divides
a product of primitive root differences. Thus the lattice in each
weight is exactly \(\Z L_T\), even if \(L_T\) itself is imprimitive.

For \(0<T<\min(\delta,\kappa)\) the absolute coefficients are
\(B=\binom q{\beta_0,\ldots,\beta_{m-1}}\) with
\(\sum \beta_j=q,\ \sum j\beta_j=T\), now indexing by the deficit
from \(m\). Since \(q\mid B\beta_j\) for every \(j\), also \(q\mid BT\).
For any prime \(\lambda\) put
\(h=\lambda^{\min(v_\lambda(q),v_\lambda(T))}\).
The term \(w_m^{q-h}w_{m-T/h}^h\) has absolute coefficient
\(\binom qh=(q/h)\binom{q-1}{h-1}\).
The last factor is a unit at \(\lambda\), since the coefficients of
\((1+x)^{q-1}\) below degree \(h\) agree modulo \(\lambda\) with
those of \((1+x)^{-1}\). This attains the asserted valuation at every
prime. The case \(T=0\) is immediate. Taking the quotient by a single
integer vector gives one cyclic factor of order its content. This
proves Theorem~\ref{thm:lattice}.

\subsection{Normal coefficients and change of base}\label{sec:change}
Over any field the sheaves \(J^h/J^{h+1}\) on \(\Delta\) are locally
free. On the line over an algebraic closure, translation is transitive
on the geometric points of \(\Delta\). The nonfree locus of a coherent
module on this integral curve is closed and misses the generic point,
so translation forces it to be empty. The completed models and
faithfully flat descent give the result on \(C\). At a geometric
diagonal point choose a lift \(v\) of a parameter of \(\Delta\)
in the local image ring \(B\), with maximal ideal \(\mathfrak n=J+(v)\).
The element \(v\) is regular on each \(B/J^i\) by the successive
free quotients. From \(\mathfrak n^i=J^i+v\mathfrak n^{i-1}\) we obtain
\((\mathfrak n^i:v)=\mathfrak n^{i-1}\). Thus the degree \(i\) component
of \(\gr_{\mathfrak n}B\) modulo the initial form of \(v\) is
\(J^i/(J^{i+1}+vJ^i)\). Its dimension is the difference of the ordinary
graded dimensions at \(i\) and \(i-1\). In particular, under
\eqref{eq:capacity} the first normal rank loss at degree \(q\)
is exactly \(\rho_q\), even without a linear translation coordinate.

When \(u_0\) exists integrally, the splitting after \eqref{eq:center}
is stronger. In the ordinary associated graded ring at zero the
translation variable contributes a polynomial variable of degree one.
There are no equations below degree \(q\), so the entire degree \(q\)
relation space comes from the slice. Its quotient has torsion
\eqref{eq:torsgr}, also on the slice, and extension by \(\Z[u_0]\)
gives the normal torsion along the line. Modulo \(I^{q+1}\) an equation
on the slice is just its degree \(q\) part. The integral span of these
parts maps onto exactly the span computed over each field, including
the vanishing reductions. Therefore
\begin{equation}\label{eq:truncated}
 ((A_{\Z}/(K_{\Z}+I_{\Z}^{q+1}))\otimes_{\Z} k)
                    \ \simeq\ A_k/(K_k+I_k^{q+1})
\end{equation}
for every field \(k\). No assertion about reduction of the unrestricted
image ideal is used.

\section{Proof of the realization theorem}\label{sec:real}
Theorem~\ref{thm:window} applies because the row lengths are consecutive. Thus \(R\)
has an integral homogeneous basis, and the same \(N\) can be used
over \(\Z\) and in every characteristic. In the following count,
the length \(p=2q+1\) need not be prime.

\subsection{Three choices of rows}
Call a row of \(B\) a principal row and group it with the external
rows allocated to it. A group is listed by its chosen degrees.
Call the short and long rows of chosen degree two short twos and
long twos, respectively. A short group consists of \(q-1\) twos and
one three, with a short two as principal row. Their sum is \(p\).
A special long group adds a one to this list and uses only long rows.

\begin{description}[leftmargin=2.8em,style=nextline]
\item[\(\mathsf C\)] Use all \(u\) short rows as principals. Allocate
\(q-2\) long twos and a long three to each. Only the one is unused.
Here \(L=pu=m-1\).
\item[\(\mathsf A\)] Use any \(u-1\) short rows and any one long row
as principals. Put that long row in the special long group as its
principal. It requires \(q-1\) long twos, a long three and the one,
including its principal. The unused short two supplements the remaining
long twos for the \(u-1\) short groups. All rows are used and \(L=m\).
\item[\(\mathsf B\)] Take \(u-p-2\) short principals and \(p+1\) long
principals. For the long groups use the special group with the one
as principal, \(q+1\) groups of \(q-2\) twos and two threes, and
\(q\) groups of \(q+1\) twos. All ordinary long principals are twos.
The number of long twos needed is
\[
        (q-1)+(q+1)(q-2)+q(q+1)=(p+2)(q-1),
\]
and the number of threes is \(1+2(q+1)=p+2\). The bound on \(u\)
supplies both. The unused long twos together with the \(p+2\) unused
short twos number \((q-2)(u-p-2)\), exactly enough for the remaining
short groups, which also have their required threes. The total is
\(L=p(u-p-2)+(p+1)^2=m\).
\end{description}
Each allocation respects the length inequality of
Theorem~\ref{thm:powers}.

Exchange the omitted short row and the chosen long principal in
\(\mathsf A\) independently. We obtain all differences within each
length. Modulo them denote the short and long parameters of weight
\(d\) by \(g,h\), setting absent entries to zero. The three forms are
\[
 \mathsf A:\ w_d-(u-1)g-h,\quad
 \mathsf B:\ w_d-(u-p-2)g-(p+1)h,\quad
 \mathsf C:\ w_d-ug.
\]
In weight one only the first two occur. Subtraction gives
\((p+1)g-ph=0\), hence \(g=p(h-g)\), \(h=(p+1)(h-g)\) and
\(w_1=m(h-g)\). The quotient is freely generated by \(h-g\).
In weight \(d\ge2\) the third form also occurs and gives \(g=h\),
so all entries vanish in the quotient. This proves integral spanning
in every weight.

\subsection{The common interval}
Put \(b_0=(p-2)u\). The external demand \(b\) is \(b_0\) for
\(\mathsf C\), one of \(b_0,b_0+1,b_0+2\) for \(\mathsf A\), and
\(b_0+4\) for \(\mathsf B\). Unless the one is a principal,
\(\sum_{i\in B}a_i b_i\ge2b\). With the one as principal this estimate
can lose \(p\). Its special long group alone contributes the relative
degree
\[
             4\binom{q-1}{2}+6(q-1)=2(q-1)(q+1)\ge p .
\]
Thus in every case \(D_B\ge2b\). The interval
\([b_0+4,2b_0]\) has \(t=b_0-3\) integers, proving
\eqref{eq:mainpowers} by Theorem~\ref{thm:powers}. Both ideals are
unit ideals off the diagonal. The completed model of
Section~\ref{sec:local} applies there as well as on the diagonal.
Since the two lengths are consecutive, \(\Delta\simeq C\).
In particular any isomorphism of the abstract images for this fixed
profile induces an isomorphism of the curves by taking \(N_N\).

\subsection{First difference and exact torsion}
Counting row lengths gives
\[
 \begin{aligned}
 D&=((p+1)q-1)u+p+1,\qquad n=(q-1)m+c,\\
 c&=(q-1)u+q+2,\qquad m-c=\kappa,\qquad
 \delta=m-p-1=p(u-1)>\kappa .
 \end{aligned}
\]
We have \(0<c<m,\ b_i\ge q\), and just one row of chosen degree one.
Thus \eqref{eq:capacity} holds. Also \(t\ge q+1\).
Theorem~\ref{thm:order} gives \(K\subset I^q\) and
\(K\not\subset I^{q+1}\). Over the integers the inclusion follows
by the centered coordinates and the rational calculation, and the
failure already holds rationally. The ambient quotient by \(I^j\)
has the monomials of degree below \(j\) in the centered coordinates
as a basis over \(\Z[u_0]\).

Now \(\delta>\kappa\) reduces \eqref{eq:rho} to
\(\lceil\kappa/P\rceil\). The \(e\) normal coordinates have no
equation in degrees \(<q\), so Section~\ref{sec:change} gives
\eqref{eq:rankmain} and the comparison with actual field images.
In degree \(q\), \eqref{eq:torsgr} gives exactly \eqref{eq:torsion}
after extension by \(u_0\). The quotient by \(J^q\) is torsion-free,
so all torsion in the quotient by \(J^{q+1}\) lies in
\(J^q/J^{q+1}\), a square-zero ideal there. At \(T=1\) the only term
of \(L_1\) is \((-1)^q q w_m^{q-1}w_{m-1}\). The full lattice
calculation excludes any smaller annihilator. Centering gives the
claimed element along the whole line. This finishes the proof of
Theorem~\ref{thm:main}.

Throughout the interval \(1\le j\le t\) the intrinsic neighborhood
has nilpotence index \(j\) over a field, with index one for a reduced
scheme. Indeed \(J^{j-1}\ne J^j\) at any point of \(\Delta\) by
Nakayama's lemma, since the image is integral and \(\Delta\) has
positive codimension. A long interval with the same support therefore
does not give a list of distinct attained fiber lengths.

\section{A curve, a surface and the sharp gap of one}\label{sec:eight}
Take four rows of length two and four of length three, all of chosen
degree one. Define \(T\subset\Y\) by
\begin{equation}\label{eq:surface}
 (z,w)\longmapsto
 \big((z+w)_{i\le4},(2z+w)_{i>4},5z+3w\big).
\end{equation}
This is a closed immersion. Projection to one short row is finite,
hence the displayed map is finite by the graph argument. Subtracting
a short divisor from a long one recovers \(z\), and then subtracting
\(z\) from the short divisor recovers \(w\). Cancellation holds for
relative effective Cartier divisors on any test scheme, proving the
monomorphism assertion. The diagonal of \(C^2\) maps to \(\Delta\).

\begin{theorem}\label{thm:eight}
For this profile \(N=149\), and in both targets
\begin{equation}\label{eq:eight}
                 \Fitt_{148}=I_\Delta,\qquad
                 \Fitt_{147}=I_\Delta I_T ,
\end{equation}
where the modules and ideals are taken in the indicated target.
The statements hold also on the integral line. The two closed
subschemes at each threshold agree in the ambient space. Thus
\(N_{149}\simeq C\) and \((N_{148})_{\red}=T\simeq C^2\) over a field.
The nilradical of \(N_{148}\) is the pushforward from \(\Delta\) of
\[
              (I_{T/\Y}/I_{T/\Y}^2)|_\Delta ,
\]
a locally free module on \(\Delta\) of rank \(26\), with square zero.
The length equals \(148\) exactly on \(T\setminus\Delta\).
\end{theorem}

\subsection{Two length calculations}
The length at total collision is the number of basis elements in
Appendix~\ref{sec:window}. For this count, order the long rows first and form the set
\(S=\{r+8j_r:1\le r\le8\}\) with \(0\le j_r\le2\) for \(r\le4\)
and \(0\le j_r\le1\) otherwise. To compute the table, sort the elements
of the set and prepend zero. Reject the set if any gap exceeds eight. If the largest occupied \(i>8\)
with \(i-8\) absent does not exist, count one. Otherwise replace \(i\)
by the first unoccupied \(j>i\) with \(j-8\) occupied and
\(j\not\equiv i\bmod 8\), and repeat, counting zero if \(j>20\).
The degree for counting is the original \(\sum j_r\).
\[
\begin{array}{c|rrrrrr|r}
 \#\{r:j_r=2\}\ \backslash\ \text{degree}&0&1&2&3&4&5&\text{sum}\\ \hline
 0&1&7&23&42&40&6&119\\
 1&0&0&0&3&12&15&30\\
 \ge2&0&0&0&0&0&0&0
\end{array}
\]
One can obtain each entry by summing the indicated zero or one over
subsets of the first four indices taking value two and disjoint
subsets of all eight taking value one. Of \(3^4 2^4=1296\) sets,
\(128\) fail the initial gap test and \(1019\) exit at the upper
boundary. Thus all degrees above five are empty and the integral
rank is \(149\).

Off the diagonal of \eqref{eq:surface}, choose the three rows whose
selected points are \(w\). If \(j\) of the five remaining rows are
long, exactly \(j\) active length-two rows remain at \(z\). The
contribution at \(w\) is one. The counts are
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 \binom4j\binom4{5-j}&4&24&24&4\\
 \text{length per branch}&1&2&3&6
\end{array}
\]
For the last line, eliminate the last of \(j\) square-zero variables
by the sum. The second elementary equation kills the sum of pairwise
products of the remaining variables. For three remaining variables it
also kills their triple product by multiplication by any of them.
All higher equations and the eliminated square then follow. This
gives the stated dimensions in every characteristic. Hence there are
\(56\) branches of total length \(148\), whereas over \(\Delta\)
there is one branch.

\subsection{Initial columns}
On the line write the selected roots as \(x_1,\ldots,x_4,y_1,\ldots,y_4\)
in short and long rows. In \(R\), \(x_i^2=y_j^3=0\). On \(T\) write
the short and long polynomials as \(KL,K^2L\) and the total as
\(K^5L^3\), where in this paragraph \(K=X+k,\ L=X+l\).
A short and a long first coefficient \(g,h\) recover \(k=h-g\),
\(l=2g-h\). Retain \(k,\eta=k-l\) and subtract the predictions on \(T\)
from the remaining \(26\) parameters, denoting the differences by \(z_\nu\).
Thus \(I_T=(z_\nu)\), \(I_\Delta=(\eta,z_\nu)\). By the constant
family along \(\Delta\) and the generic length on \(T\), the ideal
\(B_2\) of second minors of our \(149\)-generator presentation satisfies
\begin{equation}\label{eq:intersection}
 B_2\subset I_\Delta^2\cap I_T=I_\Delta I_T=:B,\qquad
                         B\cap\mm^3=\mm B.
\end{equation}
The same reasoning works over \(\Z\), since the coordinate ring of
\(T\) is a domain. It remains to obtain all degree-two generators.

Use \eqref{eq:remainder} for subsets of the following types, listing
short rows first. No external allocation is required for that formula.
\[
 \begin{array}{c|ccc}
 \text{type}&\#\text{ rows}&\sum(\ell_i-1)&\text{first weight}\\ \hline
 A=(4,0)&4&4&1\\
 B'=(2,1)&3&4&2\\
 C'=(1,2)&3&5&1
 \end{array}
\]
Use \(A_d,B'_d,C'_d\) to denote the corresponding forms \(L_{B,d}\)
over all label choices. At weight one the \(C'_1\) span the linear
parts of \(I_T\), by exchanges and \(w_1-g-2h\). Adding \(A_1\)
gives the linear parts of \(I_\Delta\), since \(A_1|_T=\eta\).
At weight two the \(C'_2\) first identify equal lengths and eliminate
\(w_2\). The remaining two coefficient pairs from \(A_2,B'_2\) are
\((-3,2),(-1,1)\), with determinant \(-1\). At weight at least three
either \(A,B'\) or \(B',C'\) suffice. Indeed at weight three
\(B'_{j,3}+B'_{k,3}-C'_{i;jk,3}=w_3=A_3\), where \(j,k\) are distinct
long labels, and in larger weights all forms equal \(w_d\).

For a subset \(E\) of one of these types put
\(M_E=\prod_{i\in E}r_i^{\ell_i-1}\), where \(r_i\) is its root variable.
Call \eqref{eq:remainder}, with \(v=\min(|E|-1,8-d)\), the raw column
for weight \(d\). Its coefficient there is \(h_s(r_E)\).
Choose any bounded monomial of degree \(s\) in this complete symmetric
function and multiply by its complement to \(M_E\). This gives \(M_E\)
with coefficient one, since each other term exceeds some bound. The
following substitutions give functionals with unit values in the
required degrees of \(R\). Each substitution respects the total
equation since the characteristic polynomial of each group of roots
is a pure power of \(X\).

\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(A\) put \(x_i=t_i,\ y_i=-t_i,\ t_i^2=0\). Extraction of
\(t_1t_2t_3t_4\) defines a functional \(\phi\) with
\(\phi(e_4(x))=1\). It kills the degree-four part of every raw
\(B',C'\) column, which uses at most three variables.
\item For \(B'\) pair the two selected short roots with the two other
short roots as opposite square-zero pairs. Take the selected long root
and two outside long roots to be \(a,b,-a-b\) with
\(a^3=b^2+ab+a^2=0\), and set the last root to zero. This block has
basis \(a^i b^j,\ i<3,\ j<2\). Both \(M_E\) and \(bM_E\) have unit
coordinates in degrees four and five.
\item For \(C'\) use two blocks
\(\Z[a,b]/(b^2,a^2+ab)\), each with long roots \(a,-a-b\) and short
root \(b\). The two long squares are \(-ab,ab\).
Put the selected long roots in different blocks and the selected
short root in the remaining opposite square-zero pair. This detects
\(M_E\) with a unit. To kill a second such monomial with a different
short label, put its short root in a three-root block. For equal short
labels and long pairs meeting in one label, place the second pair
together in one block. In both cases the roles can be interchanged.
\item For a specified long \(y\), put it at \(a\) in one block of
(c), use two opposite short-long pairs and set the last short root
to zero. Extraction of the top monomial, up to sign, gives a fourth
degree functional \(\psi\) with
\(\psi(e_4(x))=0,\ \psi(y e_3(x))=1\).
\end{enumerate}
These substitutions work over \(\Z\) and after every field reduction.
They detect each desired entry by multiplication and projection to a
single degree. This proves the first equality of \eqref{eq:eight}
by the degree-one lifting argument of Section~\ref{sec:minors}.

\subsection{All the second minors}
A functional on \(R\) in one degree gives
an allowed row combination. Determinants of two such rows and two
linearized columns belong to the degree-two initial span.
\begin{enumerate}[label=\textup{\arabic*.}]
\item For \(C'_1 A_1\) use degrees five and four. An \(A\) column
has no degree-five part. For two \(C'_1\)'s use the separating
functionals in (c). Relative to a fixed second long pair \(e\) and
short label \(i\), a first term not directly separable can be rewritten
\[
 C'_{i;f,1}=C'_{j;f,1}+C'_{i;g,1}-C'_{j;g,1},
                  \qquad j\ne i,\quad |g\cap e|=1 .
\]
This includes squares. We do not need \(A_1^2\).
\item Pair \(C'_1\) with a higher weight. Raw \(A,B'\) columns have
zero degree-five part, so use degree five and the target degree of
the other column. Only \(C'_2\) remains. Its raw column has
degree-five part \(C'_1M_E\) with the same labels. Detect the first
column in degree five while killing this term, using (c) and the
preceding rewrite. A degree-four functional detects \(h_4(r_E)\)
in the second column, by composing a top functional with complementary
multiplication.
\item Pair \(A_1\) with a higher weight. Use \(\phi\) and a target
functional for any raw \(B',C'\) column. Only \(A_1A_2\) remains.
Let \(U\) denote \eqref{eq:remainder} for \(A,v=3\).
The degree-four parts of \(U,yU\) are \(A_1 e_4(x), A_2 y e_3(x)\).
Use \(\phi,\psi\).
\item For two higher weights, first suppose one form comes from
\(B'\) or \(C'\). Multiply its column up to target degree five as
in (b) or (c). Use the other raw column at its target degree
\(s\le4\), representing weights at least three by \(A,B'\).
Only a raw \(C'_2\) can give a nonzero entry in degree five in
that second column. It is a multiple of \(C'_1\). The opposite
entry has weight \(d+5-s\ge3\) if the first weight is \(d\), so
step 2 removes the cross term. For two \(A\)'s, rewrite any weight
at least three via \(B',C'\). To get \(A_2^2\) use \(U,yU\) with
a degree-three functional detecting \(e_3(x)\) and the degree-four
functional \(\psi\). The unwanted entry vanishes since
\(\psi(e_4(x))=0\).
\end{enumerate}
This spans all \(26\cdot27/2+26=377\) quadratic directions of
\(B/\mm B\). Equation~\eqref{eq:intersection} and positive weights now
give equality. Finally \(T\subset Z\) by the explicit choices of roots
in \eqref{eq:surface}, and Theorem~\ref{thm:order} gives
\(I_{Z/\Y}\subset I_\Delta^2\) since \(q_0=2\). The latter inclusion
over \(\Z\) follows from the rational one by the displayed integral
coordinates. Hence \(I_{Z/\Y}\subset I_\Delta I_T\). No nilpotent
direction is lost on restriction. The nilradical
\(I_T/I_\Delta I_T\) has the stated description since \(T,\Y\)
are smooth and \(T\) has codimension \(26\). At points of \(T\) the two moving points use the same
uniformizer when they coincide and distinct local parameters otherwise.
Thus the identification of completed maps also identifies the ideal of
\(T\) by \eqref{eq:surface}. Transfer by the local
models proves Theorem~\ref{thm:eight}.

\section{The simple-root locus and the limits of the product formula}\label{sec:branches}
Assume each row and the total divisor separately have simple support.
Different rows may share points. Work at a geometric point of the image
and label the roots on an \'etale chart. Join row \(i\) to column \(j\)
when a root in the row equals total root \(j\). Let \(\HH\) be the set
of matchings with row demands \(a_i\) and column demands one, and put
\(h=|\HH|>0\). Use \(x_e\) for the corresponding root differences
and \(\EE\) for the edges occurring in at least one matching.
Remaining coordinates will be called free coordinates. Set
\[
 J_M=(x_e:e\in M),\quad P_B=(x_e:e\in B),\quad
 h_B=\#\{M\in\HH:M\subseteq B\}\qquad(B\subseteq\EE).
\]
Here \(M\) as an index denotes a matching.

\begin{prop}\label{prop:mon}
In the completed ambient local ring the image ideal is
\(K=\bigcap_{M\in\HH}J_M\). For \(1\le l\le h\) the ambient Fitting
ideal \(U_l\) of the length-at-least-\(l\) stratum is
\begin{equation}\label{eq:mon}
 U_l=\sum_{\substack{\mathcal V\subseteq\HH\\|\mathcal V|=h-l+1}}
                 \prod_{M\in\mathcal V}J_M
     =\bigcap_{B\subseteq\EE} P_B^{(h_B-l+1)_+}.
\end{equation}
The exponent zero means the unit ideal. The intrinsic ideal lifts to
\(K+U_l\). For \(l>h\) both ideals are units.
\end{prop}
\begin{proof}
On the ordered \'etale chart invert the differences that are nonzero
at the point. Each possible choice of roots in a row gives a section
of the row cover. Matching to the simple total divisor then imposes
exactly the selected equalities. At a common support point use the
same local parameter on the curve for all its occurrences. The root
differences for different edges are independent, since the total roots
are retained. Thus the direct image splits locally into the sum of
the cyclic modules \(A_{\rm loc}/J_M\), one per matching. This gives
the kernel and a block presentation giving the first expression in
\eqref{eq:mon}. The chart calculation precedes completion, so detection
of powers and radicals can equally be made by \'etale descent.

For the second expression adjoin the \emph{same} variable \(y\)
to all ideals. The coefficient ideal in \(y\)-degree \(l-1\) of
\(\prod_M(J_M+(y))\) is the indicated sum of products. By
\cite[Lemma 3.2]{CH} this full product is the intersection, over
nonempty \(\mathcal V\subseteq\HH\), of
\((\sum_{M\in\mathcal V}J_M+(y))^{|\mathcal V|}\).
Taking homogeneous components commutes with intersections. The
exponent drops by \(l-1\), with lower bound zero. For a fixed union
of edges one may take all matchings contained there. Adding the
remaining \(B\)'s merely adds redundant factors. These polynomial
identities persist under localization and completion.
\end{proof}

\subsection{Reducedness and nilpotence}
Set \(k=h-l+1\), \(B_k=U_{h-k+1}\), \(R_k=\sqrt{B_k}\).
A monomial belongs to \(R_k\) precisely when its support meets at
least \(k\) matchings. This follows from the first expression in
\eqref{eq:mon} by allowing large powers. In particular \(K\subseteq R_k\).

\begin{lemma}\label{lem:shared}
If \(h\ge3\), some edge belongs to at least two but not all matchings.
\end{lemma}
\begin{proof}
Remove columns assigned to the same row in every matching and decrease
the demands accordingly. Suppose the remaining matchings are pairwise
edge-disjoint. Fix two, \(M_0,M_1\). Each remaining column gives an arc
from its row under \(M_0\) to its row under \(M_1\). The resulting
directed multigraph is balanced and loopless. Switching a directed
simple cycle gives another matching. A cycle using a proper subset of
the columns would produce a distinct matching sharing an edge with
\(M_0\). Hence the graph is a single directed simple cycle. Every
remaining positive row demand is one. A third matching gives, for
any fixed column, an arc from the same start to a different vertex
from both its start and its successor. Follow the original cycle from
this vertex back to the start. The new arc and this path form a proper
cycle on distinct columns. Its switch gives the same contradiction.
\end{proof}

It follows that if \(h\ge3\) every intrinsic stratum \(2\le l<h\)
is nonreduced at the point. Take a shared edge missed by \(M_0\),
choose two matchings using it, then take \(k-2\) of the remaining
\(h-3\) matchings and one edge outside \(M_0\) from each. The product
has degree \(k-1\), meets at least \(k\) matchings and misses \(M_0\).
It is in \(R_k\) but outside the monomial ideal \(B_k+K\).
The top local stratum \(l=h\) is reduced, and the intrinsic \(l=1\)
stratum is the reduced image.

We assign nilpotence index one to a reduced scheme.
Let \(\mathcal F_k\) consist of edge subsets meeting at least \(k\)
matchings. Put \(t_B=(h_B-l+1)_+\) and define
\[
 \tau_B=\min_{F\in\mathcal F_k}|B\cap F|,\qquad
 \tau_{B,M_0}=\min_{\substack{F\in\mathcal F_k\\F\cap M_0=\varnothing}}
                         |B\cap F|
\]
with minimum of an empty family equal to infinity. Then the indices
in the two targets are respectively
\begin{equation}\label{eq:nil}
 \max\left(1,\max_{B:t_B>0}\left\lceil\frac{t_B}{\tau_B}\right\rceil\right),
 \qquad
 \max\left(1,\max_{\substack{B,M_0\\t_B>0}}
                    \left\lceil\frac{t_B}{\tau_{B,M_0}}\right\rceil\right).
\end{equation}
Division by infinity gives zero. A finite denominator is positive
when \(t_B>0\), since edges outside \(B\) meet at most \(h-h_B<k\)
matchings. In a product of \(j\) generators of \(R_k\) the minimum
degree in \(B\) is \(j\tau_B\), attained by repeating a minimizing
support. For the product to avoid \(K\) all factors must miss one
and the same \(M_0\). This gives the second minimum and proves both
bounds by \eqref{eq:mon}.

For any prescribed \(d\ge2\) take \(s\) pairs of rows, each pair
of lengths two and three with chosen degrees one, and \(2^{s-1}\ge d\).
Both rows of each pair contain the same two points. The third point
of the longer row is new. Use disjoint supports across pairs and take
the total to consist of the two common points from each pair.
Then \(h=2^s\) and every active edge belongs to \(2^{s-1}\)
matchings. For \(l=h-d+1\) an active variable satisfies
\(x_e^d\in B_d\) while \(x_e^{d-1}\notin B_d+K\), by degree and
a missed matching. Formula \eqref{eq:nil} gives the upper bound \(d\).
Thus the intrinsic index is exactly \(d\), already with lengths two
and three. The local length \(h\) may be smaller than the global
maximum.

\subsection{When do the successive radicals multiply correctly?}
Write \(d_e=\#\{M:e\in M\}\) and \(e_M=\#\{e\in M:d_e=1\}\).
\begin{theorem}\label{thm:product}
For \(1\le k\le h\), \(\prod_{j=1}^k R_j\subseteq B_k\).
The ambient equality holds if and only if
\begin{equation}\label{eq:product}
       \#\{M:\exists e\in M,\ d_e\le s\}\le s
                         \qquad (1\le s<k).
\end{equation}
For \(k<h\) the intrinsic equality holds if and only if
\begin{equation}\label{eq:intrprod}
       \#\{M:\exists e\in M\setminus M_0,\ d_e\le s\}\le s
              \qquad(M_0\in\HH,\ 1\le s<k).
\end{equation}
For \(k=h\) both sides vanish in the image. If \(h\ge3\), for \(k=2\)
the quotient of the actual ideal by the product in either target
is free over the completed ring of the free coordinates of rank
\(\sum_{M<M'} e_M e_{M'}\), using any ordering of the matchings.
\end{theorem}
\begin{proof}
Take monomials from \(R_1,\ldots,R_k\) in that order. At stage \(j\)
there is a matching hit by the current monomial that has not yet
been used. Choose an edge in the intersection. This proves containment.
Conversely \(B_k\) is generated in degree \(k\) by taking an edge
from each of \(k\) distinct matchings. A degree \(k\) monomial in the
product must contribute one variable to each factor. Sorting its
\(d_e\)'s in increasing order, with multiplicities, the \(j\)-th must
therefore be at least \(j\), and this suffices. This is forced by
\eqref{eq:product}. If that condition fails, choose low-degree edges
from \(s+1\) distinct matchings and extend to \(k\) matchings, violating
the sorted test.

Modulo \(K\) only products missing some \(M_0\) matter. Every other
matching has an edge outside \(M_0\) because the matchings have equal
size. Thus the same extension works precisely as in \eqref{eq:intrprod}.
These are monomial ideals, so adding \(K\) cannot cancel a monomial
outside both. For \(k=h\), \(B_h\subseteq K\).
At \(k=2\) the missing monomials are the products of two exclusive
edges from different matchings. They miss a third matching if \(h\ge3\).
Each already belongs to \(R_2\), so multiplying it by any active
variable puts it in \(R_1R_2\). All the missing monomials are independent
over the free coordinates, proving the formula.
\end{proof}

\begin{example}[Failure at the two highest global lengths]\label{ex:three}
Take lengths \(2,3,2\), all choices one. At total collision the two
short roots \(x,y\) determine the long root \(-x-y\). The short
squares vanish, and the second elementary equation gives \(xy=0\).
All other relations follow, so \(N=3\). At three distinct points
take the rows and the total to be
\[
          z_1+z_2,\qquad z_1+z_2+z_3,\qquad z_2+z_3,\qquad
          z_1+z_2+z_3 .
\]
Writing \(ij\) for the edge from row \(i\) to column \(j\), the matchings
are \(\{11,22,33\}\), \(\{12,21,33\}\), \(\{11,23,32\}\).
Replacing \(z_2\) in the first row by a fresh point leaves exactly
two. The top two attained lengths are therefore \(3,2\).

The exclusive counts are \(1,2,2\). In active degree two, \(B_2\) has
\(\binom72-2+2=21\) monomials. To count them, exclude the two same-matching pairs
of exclusive edges and include \(11^2,33^2\), using edge names for
variables. The product \(R_1R_2\) has \(13\), those containing \(11\)
or \(33\). Both lose exactly
\[
                  11\cdot33,\quad 11\cdot12,\quad 11\cdot21,\quad
                  33\cdot23,\quad 33\cdot32
\]
on passage to the image. The intrinsic dimensions are \(16\) and \(8\).
For instance \(x_{12}x_{23}\) is missing from the product.
This disproves a general product rule even at the top two attained
lengths.
\end{example}

\subsection{Scope}
For an arbitrary original profile the table formula and the finite
presentation determine all the strata, but do not provide a closed
classification of the entire sequence at repeated roots. In particular
the enlargement in Corollary~\ref{cor:enlarge} gives no converse for
the original profile. Integral freeness of the zero algebra for arbitrary
row lengths is a separate question. The torsion of
Theorem~\ref{thm:main} occurs in the target after a power truncation
and does not settle that question.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\appendix
\section{An integral basis for two consecutive row lengths}\label{sec:window}
An integral basis of the finite quotient gives a common Fitting
index in all characteristics. The passage from the affine basis
theorem to this quotient involves an intersection. Restricting a
rational basis or two separate integral bases need not give an
integral basis of the intersection.

\subsection{Statement}
Allow \(a_r=0\) or \(b_r=0\) here. Suppose there are \(d\) labelled
rows, of positive lengths differing by at most one, ordered with the
longer rows first. Thus the interval \([1,D]\), in residue classes
\(r=1,\ldots,d\) modulo \(d\), has lists of lengths \(\ell_r\).
Put \(L_c=\Z_{\le c}\). For \(S\subseteq[1,D]\) choose \(a_r\) positions
\(r+dj_{r,k}\) in class \(r\), in increasing order, and put
\begin{equation}\label{eq:part}
       \lambda^{(r)}_{a_r+1-k}=j_{r,k}-(k-1),\qquad 1\le k\le a_r .
\end{equation}
A set \(J\) differing finitely from \(L_0\) is bounded if consecutive
gaps are at most \(d\), and stable if \(J-d\subseteq J\).
For bounded, nonstable \(J\), take
\[
 \begin{aligned}
 i&=\max\{s\in J:s-d\notin J\},\\
 j&=\min\{s>i:s\notin J,\ s-d\in J,\ s\not\equiv i\pmod d\}.
 \end{aligned}
\]
Replace \(i\) by \(j\), and iterate to the stable set \(\roof(J)\)
as in \cite[Theorem 1]{KLMW}. Moves may cross the upper boundary.

\begin{theorem}\label{thm:window}
The products
\[
                    \prod_{r=1}^d s_{\lambda^{(r)}}(U_r)
\]
for which \(J=L_0\cup S\) is bounded and \(\max\roof(J)\le D\)
are a homogeneous \(\Z\)-basis of the zero algebra \eqref{eq:R}.
Their degrees are \(\sum_r|\lambda^{(r)}|\). The same basis works
after arbitrary scalar extension.
\end{theorem}
For \(d=1\) the total equation fixes both factors and the only
admissible set is \(S=[1,m]\). We assume \(d\ge2\) henceforth.

\subsection{The finite exterior-power model}
The symmetric-function calculation follows the approach of the shuffle
correspondence in \cite[Lemma 6.5 and Remark 6.6]{MWY}.
In a single row of length \(\ell\) and choice \(a\), multiplication
by the alternant \(\det(x_i^{j-1})_{i,j=1}^a\), followed by truncation
\(x_i^\ell=0\), sends the Schur basis of Lemma~\ref{lem:schur} for
\(X^\ell\) to the alternating determinants with exponent sets in
\(\{0,\ldots,\ell-1\}\). Indeed the bialternant formula gives
the exponents in \eqref{eq:part}. The relations \(h_j,\ j>\ell-a\)
map to zero since their determinants have an exponent at least
\(\ell\), and hence so do their multiples. Determinants with distinct
exponent sets have disjoint monomial supports and unit coefficients.
This identifies the row module with the exterior power of the free
module on these exponents, without dividing by \(a!\).

Multiplication by \(\prod_i(1+z x_i)\) acts on the alternating
determinants by applying the identity plus \(z\) times the raising shift to each
factor, that is, the exterior power of \(1+zT^{\mathrm t}\), where
\(T\) lowers the exponent by one. Tensoring the rows and sorting wedge
factors by global position changes basis only by signs. Now
\(Te_j=e_{j-d}\), with terms below the window set to zero. The total
equations in \eqref{eq:R} kill the images of all positive coefficients
of this multiplication operator. Over any field the dual of the
quotient, at the indicated occupations, is exactly the corresponding
block of
\begin{equation}\label{eq:fixed}
        \{v:\ (\bigwedge\nolimits^m(1+zT))v=v\}.
\end{equation}
This polynomial identity uses every coefficient in \(z\).
Checking the linear term alone or evaluating at the points of a finite
field would give a potentially weaker condition.

\subsection{Two one-sided dimensions}
Write \(J=\{\cdots<j_{-1}<j_0\}\), of charge \(c\) if
\(j_i=c+i\) for all sufficiently negative \(i\). Use finite linear
combinations of symbols \(\epsilon_J\). On a window \((-A,B]\) with
all lower positions filled and all higher ones empty, the exterior
degree is \(c+A\). Enlarge the window by adjoining filled positions
below and empty ones above. The actions in \eqref{eq:fixed} are
compatible since the added filled subspace is invariant with determinant
one, and components moving down into it wedge to zero. Thus all
computations use finite windows.

In charge \(m\) let \(K_-\) be the fixed space with all support sets
containing \(L_0\), and \(K_+\) the fixed space with all support sets
contained in \(L_D\). Ignoring occupations temporarily, the required
space in \eqref{eq:fixed} is \(K_-\cap K_+\).
For the lower condition truncate at \(dB\), \(B\ge\max(1,m)\).
Every row now has length \(B\). In a block of occupations \(c_r\)
summing to \(m\), the total equation makes each reciprocal chosen
factor invertible with inverse the product of all the others.
Its degree at most \(m-c_r\le B-c_r\) makes all the row relations
redundant. This is the factorization of \(X^m\) into monic factors
of degrees \(c_r\). Iterating Lemma~\ref{lem:schur} gives dimension
\(m!/\prod c_r!\). Summing gives \(d^m\), constant under further
enlargement. Therefore \(\dim K_-=d^m\) in every characteristic.

Use particle-hole reflection
\[
 \Phi_D(J)=\{D+1-j:j\notin J\},\qquad
 C_D\epsilon_J=(-1)^{E_c(J)}\epsilon_{\Phi_D(J)},\qquad
 E_c(J)=\sum_{i\le0}(j_i-c-i).
\]
It changes charge \(c\) to \(D-c\). In the symmetric window
\((-A,D+A]\), with occupied positions \(t_1<\dots<t_{c+A}\), the
exponent is \(\sum_h(t_h+A-h)\), the sign exponent for bringing the
occupied positions to the front. This is exterior complement followed
by reversal up to a common sign. By the top exterior pairing,
complement converts a determinant-one operator \(g\) into
\(g^{-\mathrm t}\) on the complementary degree. Reversal sends
\(T^{\mathrm t}\) back to \(T\). Consequently reflection carries the
action of \(1+zT\) to that of its inverse, with the same fixed condition.
It exchanges the upper bound \(D\) with the filled lower tail at zero.
It follows that \(\dim K_+=d^{D-m}=d^n\).

\subsection{One triangular family for both bounds}
For equal charges put \(J\le_B H\) if \(j_i\le h_i\) for all \(i\).
For triangularity use instead lexicographic order starting from
sufficiently negative positions. The dimension formula and triangular
construction are due to Kreiman, Lakshmibai, Magyar and Weyman
\cite[Theorems 1 and 2(i), Proposition 3 and the divided-power
construction on p.~7]{KLMW}. For stable \(H\) the
dimension over \(\C\) of the Demazure space generated from
\(\epsilon_H\) by the positive simple root operators is the number
of bounded \(J\) of the same charge with \(\roof(J)\le_B H\).
For each bounded \(J\) there is a vector \(v'_J\) obtained from
\(\epsilon_{\roof(J)}\) by reversing the roof moves using divided
powers of the periodic root operators. It is triangular in the wedge
basis with leading coefficient \(\pm1\) at \(\epsilon_J\).

For a move \(i\to j\) let \(A_{ij}=\sum_{h\in\Z}E_{i+hd,j+hd}\)
on the one-particle space. The induced Lie operator is denoted
\(\widehat E_{ij}\). In each maximal consecutive run of up moves whose
sources are congruent modulo \(d\), group equal differences \(j-i\),
with multiplicities \(\mu\). The operators within a run commute since
no destination has the source residue. Proposition 3 of \cite{KLMW}
gives the product of the \(\mu!\)'s, up to sign, for the successive
leading coefficients before correction. Each \(A_{ij}\) squares to
zero, and the coefficient of \(y^\mu\) in the exterior action of
\(1+yA_{ij}\) is the integral divided power of \(\widehat E_{ij}\).
This follows by choosing the \(\mu\) moved factors once, instead of
ordering them in \(\mu!\) ways. It proves integrality of the corrected
vectors and cancels exactly the factorials in the diagonal entries.
In particular every finite subfamily remains independent over every
field.

Stable wedges are fixed by \eqref{eq:fixed} since the occupied subspace
is invariant with determinant one. The matrices \(A_{ij}\) commute
with \(T\), also after lower truncation since both shifts go down.
Thus \(v'_J\) is fixed. The lowering operations preserve a filled
tail and an empty upper interval whenever those conditions hold for
the starting wedge. Every nonzero term of a divided power changes the
residue counts and the sum of positions by the same amounts. Hence
all terms of \(v'_J\) have the relative residue counts and energy
of \(J\), using the nonzero leading term. Thus each vector lies in a single
occupation block.

For \(a\ge0\) put \(H_a=L_0\cup\{d,2d,\ldots,ad\}\). For a bounded
set of charge \(a\),
\begin{equation}\label{eq:lower}
           J\supseteq L_0\quad\Longleftrightarrow\quad
                         \roof(J)\le_B H_a .
\end{equation}
Indeed the up operation preserves the filled tail. A stable set is
bounded, so its \(i\)-th positive position is at most \(id\) if it has
that tail. Conversely \(J\le_B\roof(J)\), and \(j_i\ge a+i\) for
each \(i\le0\) by strict increase and the eventual equality. The tail
of \(H_a\) forces equality there. This is the one-sided example
in \cite[p.~7]{KLMW}. The successive
positive gaps are arbitrary integers in \([1,d]\), so there are
\(d^a\) such sets. The corresponding vectors give a basis of \(K_-\)
for \(a=m\), and the complex Demazure dimension for \(H_a\) is \(d^a\).

Put \(H^+=\Phi_D(H_n)\). Reflection preserves stability and the order
\(\le_B\) because taking complements and reversing positions each reverse the
order in a common finite window. Hence for stable \(R'\) of charge \(m\)
\[
                 R'\subseteq L_D\quad\Longleftrightarrow\quad
                          R'\le_B H^+ ,
\]
by applying \eqref{eq:lower} to the reflected stable set.
To count bounded indices for this condition, use reflection on the
complex Demazure spaces only. Applying the same exterior complement
identity to \(1+yA_{ij}\) and taking the linear term gives
\[
 C_D\widehat E_{ij}C_D^{-1}=-\widehat E_{D+1-j,D+1-i}.
\]
It therefore permutes the positive simple root operators
(\(j=i+1\)) up to sign and exchanges the extremal lines.
The dimensions for \(H^+\) and \(H_n\) are equal. This argument does
not require reflection to preserve the bounded indexing sets.
By the complex counting result there are exactly \(d^n\) bounded
indices with roof contained in \(L_D\). Their corrected vectors
belong to \(K_+\) and, by the unit leading terms and the field-independent
dimension, form a basis there over any field.

Both spaces are thus spanned by subsets of the \emph{same} independent
family. Their intersection is spanned by the common indices, exactly
those of Theorem~\ref{thm:window}. Taking the specified occupation
block is legitimate by homogeneity in the residue counts. The pairing
of these vectors with the corresponding Schur classes is triangular
with diagonal \(\pm1\), up to the signs for sorting wedge factors.
Those classes are consequently a basis over every field. The integral
quotient is finitely generated over \(\Z\), and its reductions in all
prime characteristics have the same dimension as its rationalization.
It is torsion-free. The proposed classes span it integrally as well,
since their cokernel vanishes rationally and modulo each prime.
This proves Theorem~\ref{thm:window}.

The common upper and lower boundaries in one numbering are essential
in this proof. The argument gives no integral freeness statement for
arbitrary gaps between the row lengths.

\end{document}